\documentclass[11pt,a4paper]{article}
\usepackage[margin=28mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,mathtools}
\usepackage{xcolor,fancyhdr,booktabs}
\definecolor{navy}{RGB}{27,56,92}
\definecolor{sea}{RGB}{0,113,107}
\usepackage[colorlinks,linkcolor=navy,citecolor=sea,urlcolor=navy]{hyperref}
\hypersetup{pdftitle={Dense Purification and the Limits of Quantum Reconstruction},pdfauthor={Yangcheng Li},pdfdisplaydoctitle=true}
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\id}{\mathrm{id}}

\newcommand{\LT}{\mathsf L}
\newcommand{\ext}{\operatorname{ext}}
\newcommand{\relint}{\operatorname{relint}}
\newcommand{\op}{\mathrm{op}}

\title{\vspace{-1.3em}\bfseries Dense Purification and the Limits of\\[.12em] Quantum Reconstruction}
\author{Yangcheng Li\\[.3em]
\small School of Mathematical Sciences, South China Normal University\\
\small Guangzhou, China\\[.15em]
\small\href{mailto:liyc@m.scnu.edu.cn}{\texttt{liyc@m.scnu.edu.cn}}}
\date{}
\begin{document}
\maketitle\thispagestyle{plain}\vspace{-1.15em}
\begin{abstract}
Can dense existence of purifications replace exact existence if any two pure extensions of the same state are interconvertible by channels on the auxiliary systems? We construct two negative examples in finite-dimensional causal theories with local tomography and restricted measurements. Each theory is generated by one disk system. On every tensor power the purifiable states are dense, yet only countably many mixed disk states admit any purification. The first theory achieves density with an identical auxiliary copy. In the second, all normalized state spaces are semialgebraic and all pure-state sets are compact, but no bounded auxiliary size suffices. For a fixed pure source on two disks, the worst conversion error at $m$ copies jumps from zero at equal marginals to $1-2^{-m}$ at every positive tolerance. In the compact example the jump disappears if both auxiliary sizes are fixed.
\end{abstract}

\section{Introduction}
Suppose a laboratory can approximate any state by keeping part of a pure preparation. Suppose also that whenever two pure preparations give exactly the same state to that laboratory, a channel on the other side converts the first preparation to the second. A tempting strategy is to approximate a desired extension by pure preparations and then apply the conversion rule. The difficulty is that the retained marginal varies along the approximating sequence. Equality of two marginals is a constraint on a pair of preparations. Density by itself controls only one marginal at a time.

We exhibit this obstruction in two theories defined on all finite tensor powers of one elementary system. In both, the one-system state space is a disk. A mixed marginal of a pure state identifies a particular position in a countable list of correlated preparations. Exact coincidences therefore provide enough information to route the appropriate auxiliary wires. Nearby marginals need not identify related preparations. A single binary measurement detects the resulting failure of conversion with an error approaching one under repetition.

\paragraph{Relation to purification principles.}
Chiribella, D'Ariano and Perinotti \cite{cdp} require existence for every state and essential uniqueness by reversible dynamics on a common purifying system. Under the hypotheses of Chiribella \cite[Principle~5 and Proposition~4]{universal}, a purification can generate every extension by local processing. Our comparison rule concerns only pure extensions. The failure of the corresponding assertion for mixed extensions will be visible in a perfectly correlated classical record.

Nakahira \cite[Counterexample~1 and Appendix~G]{nakahira} separates fixed-purifying-system purification from quantum theory. There every state has a purification on a designated type, and the uniqueness clause is restricted to that type. The normalized state spaces are quantum. Here existence is weakened to density, the comparison runs over \emph{all} auxiliary types, and the converting channels need not be reversible. The disk already excludes complex quantum geometry. Our examples do not contradict reconstruction with exact existence and reversible uniqueness.

Janotta and Lal \cite[Definition~7 and Theorem~9]{jl} analyze composite states through conditioning by restricted local effects. Rolino et al.\ \cite[Theorems~4 and~7, Corollary~8]{rol} study circuit structure and reversibility in minimal operational theories. We specify a particular set of destructive tests and verify the form of each branch directly. The construction uses neither a general classification of reversible gates nor an assumption that entangled states span each composite.

Campidell and Netzer \cite{cn} study purification for proper convex cones under specified tensor-cone hypotheses, including existence results for interior points of indecomposable homogeneous cones. Our disk generates a Lorentz cone, but our composite fails positivity on a product of mathematical dual effects, as verified in Section~\ref{sec:scope}. We take extremality in the operational base at each arity. This distinction matters already for the two-port source.

\paragraph{What the two examples separate.}
In \cite{li1}, exact existence and ordinary comparison yield a reconstruction under local equivalence. We replace exact existence by density while retaining comparison. The other reconstruction \cite{li3} assumes pure-state transitivity in addition to density and local equivalence. Both models here violate that transitivity already on the disk. They test the role of the hypotheses in these two statements. They do not establish a minimal axiom system. The independent contribution here consists of the two circuit constructions and the fixed-source error law. All their properties are proved below without invoking either reconstruction.

\section{The comparison problem}
A system $A$ has a finite-dimensional real vector space $V_A$, a closed pointed generating cone $C_A$, a deterministic effect $u_A$, and a compact normalized base $\Omega_A=\{x\in C_A:u_A(x)=1\}$. Write $P_A=\ext\Omega_A$. Purity means extremality in this base. For normalized states, internality means membership in $\relint\Omega_A=\Omega_A\cap\operatorname{int} C_A$. Write $C_A^*$ for the mathematical dual cone and $E_A\subseteq C_A^*$ for the cone generated by physical effects. A binary outcome is a physically implemented member of a two-outcome measurement. Composites have $V_{AB}=V_A\otimes V_B$ and $u_{AB}=u_A\otimes u_B$. Physical product tests separate states. The marginal $\psi_X$ of $\psi$ on $XB$ is $(\id_X\otimes u_B)\psi$.

An extension is a normalized state with the prescribed marginal. A purification is a pure extension. The trivial type is the zeroth power. The allowed finite tests include randomization, classical conditioning, coarse-graining, swaps and parallel and sequential composition as specified below. An event is an individual branch. A channel is an allowed deterministic transformation. We require physical probabilities to remain valid in the presence of arbitrary additional systems. The circuits below are causal, with a unique deterministic effect on every system. They satisfy local equivalence, denoted by $\LT$ here. Two channels agreeing on all standalone state--effect pairs act identically with every reference system. We realize this property by tensor extension and separation in Section~\ref{sec:branches}. A reversible channel has a two-sided physical channel inverse.

For a system $X$ put
\[
 \mathcal M_X=\bigcup_B\{\psi_X:\psi\in P_{XB}\}.
\]
Exact existence $\mathsf E$ means $\mathcal M_X=\Omega_X$ for every $X$. Dense purification $\mathsf D$ means $\overline{\mathcal M_X}=\Omega_X$ for every $X$. Dense self-purification restricts this union to $B=X$. We state ordinary comparison $\mathsf C$ in its equivalent arbitrary-auxiliary form. It requires that for every ordered pair $\psi\in P_{XB}$, $\phi\in P_{XC}$ with $\psi_X=\phi_X$ there be a physical channel $T:B\to C$ such that
\begin{equation}\label{eq:ordinary}
 (\id_X\otimes T)\psi=\phi.
\end{equation}
The channel may depend on the pair. The reverse direction can use another channel. This comparison is equivalent here to testing only ordered pairs on $WW$ for every type $W$, including composites. Indeed products of pure states are pure by the argument in Section~\ref{sec:pure}. Put $W=XBC$. Pad the retained $X$ with the same pure states on $B,C$ on both sides. In the second $W$ place the source auxiliary in slot $B$ and the target auxiliary in slot $C$, filling the respective unused slots with pure states. Preparing the source padding and discarding the unused target slots converts the doubled-system witness to \eqref{eq:ordinary}. The converse is restriction. This argument uses no existence assumption for a new prescribed mixed state.

The closure in $\mathsf D$ is taken after the union in the fixed space $V_X$. We write $\mathsf T$ for transitivity on $P_X$ of the closure of physical reversible channels in the group of base automorphisms, for every $X$. Taking the closure of $P_X$ itself would change the purity criterion. We also distinguish the cone of rescaled physical effects $E_X$, its closure, and the actual binary outcomes used next.

Define operational distance and directed error by
\begin{align}
 D_A(x,y)&=\sup_f |f(x)-f(y)|,\label{eq:distance}\\
 c(\psi,\phi)&=\inf_{T:B\to C}D_{XC}((\id_X\otimes T)\psi,\phi),\label{eq:error}
\end{align}
where $f$ ranges over physical binary outcomes and $T$ over channels. Precomposition of a physical test with a channel is allowed and makes the distance contractive. Separation makes it a metric. At fixed dimension it induces the vector-space topology, since the effects span the dual and are uniformly bounded on a basis of states. We write $\|v\|_{\op}=\sup_f|f(v)|$ for the corresponding norm.

For a fixed source and $t\ge0$, set
\begin{equation}\label{eq:source}
 J_\psi(t)=\sup_{C,\ \phi\in P_{XC}:\ D_X(\psi_X,\phi_X)\le t}c(\psi,\phi),
 \qquad m_X(t)=\sup_{B,\ \psi\in P_{XB}}J_\psi(t).
\end{equation}
The target auxiliary in $J_\psi$ can vary even as $t$ decreases. Define
\[
 e_{\rm cmp}=\sup_X m_X(0),\qquad
 e_{\rm near}=\sup_X\lim_{t\downarrow0}m_X(t).
\]
The limits exist by monotonicity. When restricting an error supremum to a fixed triple, we take the supremum of an empty family of errors to be zero. Exact ordinary comparison gives an attaining channel of zero error for each equal-marginal pair. A zero infimum alone would not in general provide such a channel. The supremum over target auxiliaries precedes the small-tolerance limit, while the supremum over retained systems follows it.

\begin{theorem}[Two failures of dense purification]\label{th:main}
There are two causal, locally tomographic theories with local equivalence, generated by one disk system $D$ and admitting a perfectly distinguishable pair. Both satisfy dense purification on every system and exact ordinary comparison. In each, the mixed states of $D$ admitting a purification on at least one auxiliary form a countably infinite set. Neither theory has complex quantum state spaces.
\begin{enumerate}
\item In Model~I, dense self-purification holds on all systems. The pure set of $D^2$ is not closed.
\item In Model~II, every normalized state space is semialgebraic and every pure set compact. At each fixed triple $X,B,C$, the worst error for marginal distance at most $t$ tends to zero as $t\downarrow0$. No bounded auxiliary size gives density for $D$.
\end{enumerate}
The same explicit $\psi\in P_{DD}$ works in both models. For $m\ge1$, with the first port of each copy retained,
\begin{equation}\label{eq:jump}
 \boxed{\displaystyle J_{\psi^{\otimes m}}(t)=
 \begin{cases}0 & t=0,\\ 1-2^{-m}& t>0.\end{cases}}
\end{equation}
In Model~I the positive-tolerance value already holds with $C=D^{3m}$. In both models $e_{\rm cmp}=0$ and $e_{\rm near}=1$.
\end{theorem}

The equality in \eqref{eq:jump} is for a specified source. It gives a lower bound for $m_{D^m}(t)$. The value one is obtained as a supremum over retained sizes.

\begin{proposition}[Compactness with a finite list]\label{pr:compact}
For fixed $X$, if a finite list of auxiliaries $B$ gives dense marginal images and all corresponding $P_{XB}$ are compact, every state of $X$ has a purification. If $P_{XB},P_{XC}$ are compact and \eqref{eq:ordinary} holds, then comparison errors tend uniformly to zero at that fixed triple as the marginal distance tends to zero.
\end{proposition}
\begin{proof}
The finite union of compact images is closed. For the second claim the triangle inequality and contraction give
\[
 |c(\psi,\phi)-c(\psi',\phi')|
 \le D_{XB}(\psi,\psi')+D_{XC}(\phi,\phi').
\]
Indeed this bound holds for each candidate channel and passes to the infimum in both directions. A sequence violating uniform convergence has a convergent subsequence of pairs with equal limiting marginals and strictly positive limiting error, contradicting \eqref{eq:ordinary}. No compactness of the channel set is used.
\end{proof}

\section{Construction on all tensor powers}
We first give the common induction. Section~\ref{sec:schedules} will specify at which levels to add states. The choices needed at level $n$ depend only on the lower levels, previous choices at level $n$, and a list of directions fixed in advance.

\subsection{A disk and its physical tests}

The systems are $D^n$, $n\ge0$, with $D^0$ trivial, vector spaces $V^{\otimes n}$ for $V=\mathbb R^3$, and units $u^{\otimes n}$. The elementary states are
\[
 \Omega_1=\{(1,x,y):x^2+y^2\le1\},\qquad
 u(t,x,y)=t,\qquad o=(1,0,0).
\]
The two basic destructive binary tests have respective outcomes
\begin{equation}\label{eq:tests8}
 b_\pm(t,x,y)=(t\pm x)/2,\qquad
 d_\pm(t,x,y)=(t\pm y/2)/2 .
\end{equation}
Include discarding $u$ and let $\mathcal B_0=\{b_+,b_-,d_+,d_-,u\}$. These functionals span $V^*$, and the two endpoints of the horizontal diameter are perfectly distinguishable. The tests do not include all mathematical effects of the disk.

Let $\Omega_n$ and $C_n$ denote the normalized base and its cone at level $n$. We will arrange that products, permutations and contraction of any one port by an element of $\mathcal B_0$ preserve the cones. Initially take $\Omega_0=\{1\}$. For $n\ge2$ let $\mathcal P_n$ consist of all partitions of the $n$ ports into at least two nonempty blocks. Once the lower levels are defined put
\[
 K_n=\operatorname{conv}
 \left\{\bigotimes_{I\in\mathcal P}\omega_I:
 \mathcal P\in\mathcal P_n,\ \omega_I\in\Omega_{|I|}\right\},
\]
where the factors are placed in the indicated ports.

There are only finitely many partitions, so $K_n$ is compact by induction. It contains all elementary products, spans the normalization hyperplane affinely and contains $o^{\otimes n}$ in its relative interior. For the last assertion, choose a spanning finite set of disk states averaging to $o$ with strictly positive weights. Their products give the same property at every level. All interiors of normalized sets below are relative to the normalization hyperplane.

Choose countably many distinct unit vectors $q$ on an arc avoiding the horizontal endpoints, with a single limit point not among them. Thus each chosen vector is isolated from all the others. Assign a separate vector in advance to each new state to be constructed, across \emph{all} levels. Write
\begin{equation}\label{eq:normal8}
 p_q=(1,q),\qquad h_q(t,z)=t-q\cdot z,\qquad z=(x,y).
\end{equation}
All $b\in\mathcal B_0$ are strictly positive at $p_q$. The functional $h_q$ is a supporting functional of the elementary disk. It will serve as a mathematical certificate of extremality, without ever being used as a physical outcome.

\subsection{Adding a pure state near a prescribed product}

At level $n=m+1$ with $m\ge1$, suppose that $h_q^{\otimes j}$ is nonnegative on $C_j$ for $j\le m$ for every direction assigned to this or a later level. This holds initially for $m=1$. Let $\omega$ be any internal state of $\Omega_m$. We construct a state $Z$ with first $m$ ports exactly $\omega$, as close as desired to $\omega\otimes p_q$. The choice of $\omega$ will be made generic in a specified neighborhood later.

Define normalized vectors
\begin{equation}\label{eq:defX8}
 H=\frac1m\sum_{i=1}^m
 o^{\otimes(i-1)}\otimes p_q\otimes o^{\otimes(m-i)},\qquad
 X=\frac{H-\epsilon o^{\otimes m}}{1-\epsilon}
\end{equation}
for sufficiently small $\epsilon>0$. The vector $X$ lies \emph{outside} $C_m$ because
$h_q^{\otimes m}(X)=-\epsilon/(1-\epsilon)$. Yet every single-port contraction $b_i X$ with $b\in\mathcal B_0$ is internal in $C_{m-1}$. Indeed the $i$th summand of $b_i H$ contributes a positive multiple of $o^{\otimes(m-1)}$ and the others are positive. Indeed $b_iH$ dominates $b(p_q)o^{\otimes(m-1)}/m$ in the cone order. Thus a single sufficient choice is
\[
 0<\epsilon<\min\left\{1,\ \min_{b\in\mathcal B_0}\frac{b(p_q)}{m\,b(o)}\right\}.
\]
The lower bound remaining after subtraction is a strictly positive multiple of an internal vector. This also covers $m=1$, when an internal contraction is just a positive scalar.

With a second small parameter $\eta>0$ set
\begin{equation}\label{eq:newstate8}
 Z=(\omega-\eta X)\otimes p_q+\eta X\otimes o .
\end{equation}
The first marginal on the block of size $m$ is $\omega$, and the last marginal is $(1-\eta)p_q+\eta o$. The following properties hold simultaneously for all sufficiently small $\eta$.
\begin{enumerate}
\item \emph{All physical single-port contractions are positive.} On the last port the result is $b(p_q)\omega+\eta(b(o)-b(p_q))X$, internal for small $\eta$. On an earlier port $i$, both $b_i\omega-\eta b_iX$ and $\eta b_i X$ belong to $C_{m-1}$. Indeed $b_i\omega$ is internal because the positive contraction maps $C_m$ onto $C_{m-1}$ by products with a state on which $b$ is positive. Thus the two resulting product terms are allowed at level $m$.
\item \emph{A separating functional singles out the orbit.} We have
\begin{equation}\label{eq:negative8}
 h_q^{\otimes n}(Z)=-\eta\epsilon/(1-\epsilon)<0 .
\end{equation}
On $K_n$ this functional is nonnegative by the induction hypothesis. For every \emph{other} direction $q'$ assigned to this or a later level, $h_{q'}^{\otimes n}(Z)>0$. To see the uniformity, take $c>0$ with $\omega\ge c\,o^{\otimes m}$. Then $h_{q'}^{\otimes m}(\omega)\ge c$ and the infimum of $1-q'\cdot q$ over those other directions is strictly positive by isolation of $q$. More explicitly, put $\Delta_q=\inf_{q'\ne q}(1-q'\cdot q)>0$ over these assigned directions, and let $M=\sup_{q'}|h_{q'}^{\otimes m}(X)|$, finite by continuity on the closed arc. Since $h_{q'}(o-p_q)=q'\cdot q$, the value on $Z$ is at least $c\Delta_q-\eta M$. Taking $\eta<c\Delta_q/(1+M)$ suffices. For an empty comparison list there is no constraint. This argument makes no requirement on directions used at earlier levels.
\item \emph{Arbitrarily small perturbation.} In any fixed Euclidean norm the difference $Z-\omega\otimes p_q$ tends to zero. It also tends to zero uniformly over all eventual binary effects for this fixed $m,\omega,q,\epsilon$. Indeed $X$ is a finite signed sum of normalized elementary products by \eqref{eq:defX8}. For a binary effect the difference between its values on two normalized products is at most one. Consequently
\begin{equation}\label{eq:small8}
 \|Z-\omega\otimes p_q\|_{\rm op}\le \eta(1+\epsilon)/(1-\epsilon).
\end{equation}
This estimate uses only positivity on products and is valid independently of what higher levels will be added.
\end{enumerate}

At each level take the convex hull of $K_n$ together with all the chosen $Z$ and their permutations. If there are infinitely many additions at that level require the Euclidean distances to their respective products $\omega\otimes p_q$ to tend to zero. Every accumulation point of a sequence of additions with distinct indices then belongs to $K_n$. Hence the generating set including $K_n$ is compact and so is its convex hull $\Omega_n$. For $K_n$, a contraction acts on the unique block containing the contracted port. By induction that block gives a lower-level substate or a nonnegative scalar. The remaining product is allowed on $n-1$ ports, including when it consists of just one block. The contraction and product rules thus extend to the convex hull by linearity, and the second property preserves the induction hypothesis for all later levels.

Each added state is pure. In fact the minimizers of $h_q^{\otimes n}$ form precisely the convex hull of its permutation orbit by \eqref{eq:negative8}. The distinct points in that finite orbit have the same Euclidean norm in the ordinary tensor coordinates. Strict convexity of the squared norm makes each an extreme point of the minimizing face and hence of $\Omega_n$. This proof explains how a pure state can lie arbitrarily close to a prescribed product with a mixed first factor.

\section{Pure states and ordinary comparison}

\subsection{Choosing distinct marginals}
We require two additional properties of the added states.
\begin{enumerate}
\item Every one-port marginal is internal. They are pairwise distinct, both among positions of a single added state and across the entire list of added states before permutations.
\item Every two-port marginal of an added state differs from the product of its one-port marginals.
\end{enumerate}
These can be imposed while choosing $\omega$ in any prescribed relatively open neighborhood meeting the interior. First choose $\epsilon$ in \eqref{eq:defX8}. For the first $m$ positions avoid coincidence of their marginals with one another, with the previously used countably many marginals, and with the corresponding $X_i$ (here $X_i$ denotes a one-port marginal of $X$). Also avoid product two-port marginals among these first $m$ positions. Each exclusion is a proper affine or algebraic condition in the normalization hyperplane. For example, a correlated mixture of horizontal diameter endpoints violates any prescribed product equation on a pair. The space has full affine dimension, so these countably many null sets do not exhaust an open set. Internality implies internal one-port marginals by surjectivity of discarding. The last marginal varies injectively with $\eta$, so countably many forbidden coincidences are avoided by taking $\eta$ sufficiently small outside a countable set. The two-port difference from the product for positions $i,n$ is
\[
 \eta(X_i-\omega_i)\otimes(o-p_q)\ne0 .
\]
For the one-port equalities, independent variation of the elementary factors in a product witnesses properness. The choices can be made level by level and sequentially within each level. Earlier infinite lists are still countable. The order of choices is therefore $q$, then $\epsilon$, then $\omega$, then $\eta$. All strict upper bounds on $\eta$ apply to one addition at a time. Removing a countable set from any remaining interval leaves a choice, even if the earlier marginal labels form a dense set. The prescribed two-port state below is checked separately and is registered before the generic choices.

\subsection{Finite circuits with a reference}\label{sec:branches}
The primitive operations are preparations of normalized states of any constructed base, the destructive binary tests \eqref{eq:tests8}, discarding, identities and permutations. Circuits are finite and allow parallel and sequential composition, classical randomization, control by earlier outcomes and coarse-graining. In particular, an arbitrary joint positive map is not a primitive gate. We work with unnormalized branches. Postselection retains a specified event, and its output can be normalized for state assignment only when the event has positive probability.

\paragraph{Invariant at a history.}
Let $I$ label the input ports and $R$ an arbitrary untouched reference. Order the elementary steps of a circuit consistently with its dependencies and resolve every random choice and measurement result. For each partial history $h$, let $S_h\subseteq I$ be the original input ports still present. There are a permutation $\pi_h$ of the live ports into their current order, outcomes $b_{h,i}\in\mathcal B_0$ on consumed input ports, and a positive, possibly subnormalized tensor $\xi_h$ on the surviving prepared ports such that the joint branch output on input $x_{RI}$ equals
\begin{equation}\label{eq:branch}
 (\id_R\otimes\pi_h)
 \left[
 \left(\id_{R S_h}\otimes\bigotimes_{i\in I\setminus S_h} b_{h,i}\right)
 (x_{RI})\otimes \xi_h
 \right].
\end{equation}
Here input labels specify the contractions irrespective of their order. An empty prepared register carries a nonnegative scalar. At fixed $h$, $\xi_h$ is independent of $x_{RI}$. The probability of reaching $h$ generally depends on $x_{RI}$.

\paragraph{Induction.}
Initially $S_h=I$, the permutation is trivial and $\xi_h=1$. Each possible next step preserves \eqref{eq:branch}.
\begin{enumerate}
\item A permutation changes only the ordering. A random choice of weight $p$ multiplies $\xi_h$ by $p$. A preparation of $\beta$ replaces $\xi_h$ by $\xi_h\otimes\beta$, positive by the product rule. There is no factorization assumption on $\beta$.
\item On an original port $i$, a destructive outcome $b$ removes $i$ from $S_h$ and appends the contraction $b_{h,i}=b$. Positivity follows from the single-port rule at the level including $R$ and every remaining input. This step leaves $\xi_h$ unchanged.
\item On a prepared port the same outcome replaces $\xi_h$ by its contraction on that port. This retains all correlations on the other prepared ports. For either kind of port, discarding is the case $b=u$.
\item A classical control selects the next operation for the fixed history. A coarse record can be refined internally by making the same subsequent choices for all finer histories with that record. Their outputs add by linearity. The sum need not itself have the single-history form.
\end{enumerate}
At every node the sum of child normalizations equals the parent normalization, since each binary test sums to $u$, random weights sum to one and fresh states are normalized. Consequently every leaf gives a positive substate, zero-probability leaves give zero, and the sum over leaves is deterministic. Coarse-grained events remain positive with any reference. Normalizing a nonzero selected output therefore gives a state of the prescribed base. No normalized conditional probability is used as a linear effect. For instance, if the horizontal outcomes are retained with probabilities $1/3$ and $1$ respectively, the conditional probability of the first is $1/4$ on $o$ and $1$ on the positive endpoint. These conditional values would violate \eqref{eq:weak} for $m=1$ and trivial $C$. The joint probabilities of retention and a positive result are $1/6$ and $1/3$, which obey it with equality.

\paragraph{Terminal effects.}
For a binary test on $k$ ports discard all remaining outputs. Each accepting history now has $S_h=\varnothing$ and scalar $\lambda_h=\xi_h\ge0$. Consequently every physical outcome belongs to
\begin{equation}\label{eq:testcone}
 \mathcal E_k^{\rm prod}=
 \operatorname{cone}\{b_1\otimes\cdots\otimes b_k:b_i\in\mathcal B_0\}.
\end{equation}
The complementary outcome has the same property. We use only inclusion, without assuming that every element of this cone bounded by the unit can be implemented. This finitely generated cone is closed. Indeed each generator has value at least $2^{-k}$ on $o^{\otimes k}$, so a convergent sequence has bounded nonnegative coefficient vectors after equal terms are combined. A convergent subsequence gives a representation of the limit.

\paragraph{Operational consistency.}
Product preparations span the tensor space and product tests span its dual. Thus the only functional equal to one on all normalized states is the unit. Each branch is a linear map tensored with the identity on $R$. Agreement on standalone statistics therefore gives agreement with every reference, establishing $\LT$. The horizontal endpoints supply a perfectly distinguishable pair. The construction of the state cones used only the single-port and product rules, so this verification does not presuppose any later classification of pure states.

\subsection{Exhaustion of the pure states}\label{sec:pure}
Write $\mathcal A_n$ for all newly added points at level $n$, including their permutations. Let $\mathcal Q_1$ be the boundary circle and let $\mathcal Q_n$ consist of $\mathcal A_n$ and all products on nontrivial partitions with block factors from the corresponding $\mathcal Q_j$. We verify
\[
 P_{D^n}=\mathcal Q_n.
\]
First, $K_n\cup\mathcal A_n$ is compact even in Model~I. A sequence with unbounded addition indices has a subsequence approaching $K_n$ in distance by the perturbation requirement and invariance under permutations. Its limit points along distinct indices lie in $K_n$. A sequence using only finitely many indices outside $K_n$ introduces no further limits. Thus the convex hull is already closed by finite-dimensional Carath\'eodory. An extreme point must occur in its generating set, since in any finite convex representation all terms of positive weight must equal that point. If it belongs to $K_n$, apply this argument again to the partition products defining $K_n$. A mixed factor would split the product nontrivially, as seen by discarding its complement. Recursion on strictly smaller blocks proves $P_{D^n}\subseteq\mathcal Q_n$.

Conversely the orbit argument above certifies every addition in the final base at its level. To handle products, let $x_{AB}$ have pure marginal $p$ on $A$. For every physical outcome $f$ on $B$ the two conditional substates for $f$ and $u_B-f$ sum to $p$. Extremality implies $(\id_A\otimes f)x=p f(x_B)$, including zero-weight terms. Since the physical outcomes span the dual, $x=p\otimes x_B$. In any decomposition of a product of two pure states each positive-weight term has both original marginals by extremality, and hence equals the product. Induction proves purity for every partition product. This proof uses only physical conditioning and separation. In particular a mixed limit of added points can never become an unlisted pure state after adding higher systems. Discarding or conditioning at those higher levels returns a substate of the already fixed lower cone by Section~\ref{sec:branches}.

\subsection{Matching copies across two extensions}

\begin{lemma}[Comparison by permutations and preparations]\label{lem:route8}
Every two pure extensions with the same retained marginal in the constructed theory are connected by an actual channel on the remaining ports.
\end{lemma}
\begin{proof}
Choose any product representations from the preceding classification. From the retained marginal $x$ alone construct a labelled graph on the retained ports. A boundary marginal marks a singleton disk factor. An internal marginal labels a unique pair $(A,j)$, where $A$ is a registered addition before permutation and $j$ its original slot. These labels identify types and slots, but do not assign copy numbers.

Join distinct ports $i,k$ exactly when $x_{ik}\ne x_i\otimes x_k$. Within a single added factor every pair satisfies this inequality, even after the other slots are discarded. Between factors the two-port marginal is a product. Thus the connected components are exactly the nonempty intersections of factors with the retained ports. Each component is a clique, including isolated vertices. A singleton with an internal label identifies one partially retained addition, while a singleton on the circle requires no missing slots. In particular two occurrences of the same slot label cannot be assigned to the same copy.

If extensions have the same $x$, their components match by the retained port sets themselves. For a component $K$ labelled by an addition $A$ of arity $n_A$, the set
\[
 M_K=\{1,\ldots,n_A\}\setminus\{j_i:i\in K\}
\]
is identical on both sides. For each $j\in M_K$ route the source auxiliary wire at slot $j$ of that copy to the corresponding target wire. These bijections have disjoint domains and ranges. They include the empty bijection for fully retained copies and work independently for repeated identical factors. A crossed assignment changing a component would change a pair marginal, detectable by product tomography.

More explicitly, group the source auxiliary into missing wires $B_1$ and wholly auxiliary factors $B_0$, and the target into $C_1,C_0$ in the same way. With $\Pi:B_1\to C_1$ the resulting permutation and $\gamma$ the target product on $C_0$, the channel, up to these reorderings, is
\[
 T(y)=\Pi\bigl((\id_{B_1}\otimes u_{B_0})y\bigr)\otimes\gamma .
\]
It is deterministic and acts on no retained wire. Factor by factor it gives the target exactly. Empty groups are trivial systems, so the formula includes replacement when no port is retained. The graph specifies an existence proof for a known pair of states. No single-shot identification of an unknown input is required.
\end{proof}

The counting obstruction for discrete theories in Winczewski et al.\ \cite[Theorem~7 and Proposition~8]{ce} concerns the supply of pure states. Here even the elementary circle provides a continuum of pure states. We count only the distinct \emph{mixed marginals} obtained on a given port. Every mixed one-port marginal of a pure state comes from the countable list of additions and their finite sets of positions. Thus only countably many mixed states of $D$ have any purification. In particular, there are uncountably many mixed disk states with no pure extension. The disk cannot be the normalized base of a complex matrix cone. Its linear span has dimension three, whereas the Hermitian part of a full complex matrix algebra has real dimension $d^2$.

\paragraph{A common explicit two-port state.}
In both constructions reserve the first direction $q_0=(0,1)$ at level two, with $p=(1,0,1)$. Choose all other directions on an arc with $4/5<q_y<9/10$, still with each chosen direction isolated. For example, take $s_j=4/5+1/(20j)$ and $q_j=(\sqrt{1-s_j^2},s_j)$ for $j\ge1$, and inject the remaining countable set of construction slots into these indices. Take $\omega=o$, $\epsilon=1/4$ and $\eta=1/16$ in \eqref{eq:defX8}--\eqref{eq:newstate8}. The coefficient matrix of the resulting tensor, with the first port indexing rows in the $(t,x,y)$ basis, is
\begin{equation}\label{eq:matrix8}
 \psi=(o-X/16)\otimes p+(X/16)\otimes o
 =\begin{pmatrix}1&0&15/16\\0&0&0\\0&0&-1/12\end{pmatrix},
 \qquad X=(1,0,4/3).
\end{equation}
Its two internal marginals are distinct, and the nonzero bottom-right entry gives a nonproduct pair. Here $b(X)>0$ and $b(o)>b(X)/16$ for every $b\in\mathcal B_0$. On the last port the conditional is $b(p)o+(b(o)-b(p))X/16$, strictly inside the disk cone, since $b(p)\ge1/4$ and $|b(o)-b(p)|\le1/4$. The separating value is $-1/48$. In every later direction with $s=q_y$ the value of $h_q^{\otimes2}$ is $1-15s/16-s^2/12>0$. Hence this prescribed first choice obeys the induction rules. Most importantly, the two conditional substates for the horizontal measurement on the first port are identical,
\begin{equation}\label{eq:hidden8}
 (b_+\otimes\id)\psi=(b_-\otimes\id)\psi=\psi_2/2 ,
\end{equation}
where $\psi_2$ is its second marginal.

\section{Two choices of levels}\label{sec:schedules}

\subsection{Model I. Dense self-purification}
Besides the prescribed state at level two, at every level $n=2l$ add a countable sequence of states of the form \eqref{eq:newstate8}. Choose a sequence $\alpha_j$ with dense tails in $\Omega_l$, available at this stage. For instance, successively concatenate finite $1/k$-nets for $k=1,2,\ldots$ in a fixed Euclidean norm. Before adjoining the last port, choose the internal $\omega_j\in\Omega_{2l-1}$ arbitrarily close to
\[
 \alpha_j\otimes o^{\otimes(l-1)} .
\]
Specifically take the difference in operational norm below $1/j$, and impose the generic choices above. This can be done using the norm given by the infimum of the sum of absolute coefficients in signed decompositions into elementary product states. More explicitly, for $v\in V^{\otimes k}$ this norm is
\[
 \|v\|_{\pi}=\inf\left\{\sum_j|a_j|:\ v=\sum_j a_j\,p_{j1}\otimes\cdots\otimes p_{jk},\quad p_{ji}\in\Omega_1\right\}.
\]
The products span and are bounded, so this is a finite norm. Every future binary effect takes values in $[0,1]$ on these products. Thus the norm bounds every eventual operational norm and does not require knowing later circuits. Make both \eqref{eq:small8} and the Euclidean perturbation less than $1/j$. Odd levels above one need no additions. The first $l$ ports of these pure states have dense marginals, and the auxiliary system consists of exactly $l$ ports. In particular a limit of pure states on $DD$ can be a product with a mixed factor. Indeed for $l=1$ take $\alpha_j\to o$ along a subsequence and then $q_j\to q_*$ along a further subsequence of the assigned directions. The limit $o\otimes p_{q_*}$ is the half-sum of two distinct products using the horizontal endpoints in place of $o$.

\subsection{Model II. Compact pure sets with increasing auxiliaries}
Use the prescribed state at $n=2$ for the first target $\alpha=o$. At each $n\ge3$ add just one state, with a scheduled target $\alpha\in\Omega_l$, $l<n$, now taking $\omega$ close to $\alpha\otimes o^{\otimes(n-1-l)}$. Require the two operational errors just used to be below $1/n$. One explicit schedule enumerates pairs $(l,j)$ of positive integers by increasing $l+j$, assigning the first pair to $n=2$ and increasing $n$ by one each time. Then $l<n$, and after constructing $\Omega_l$ one can choose a sequence with dense tails indexed by $j$ for that $l$. For every fixed $l$, the scheduled $j$ runs through all positive integers, with $n\to\infty$. Discarding all but the first $l$ ports of the new state gives a marginal within $1/n$ of the scheduled target. This gives density at every level. At a fixed level $n$ only the finitely many registered states of arity at most $n$ can enter a pure partition product. The classification therefore expresses the pure set as a finite union of permuted products of circles and points. The maps from the products of circles to the tensor coordinates are polynomial. By real projection their images are semialgebraic, and their finite union is compact. We allow real parameters in the defining polynomials and make no uniform description claim across levels. The convex hull of the pure set equals the normalized base by finite-dimensional compact convexity. In the normalization hyperplane of dimension $3^n-1$, at most $3^n$ points per combination suffice. Thus the base is semialgebraic by Carath\'eodory's theorem and projection over the reals \cite{realalg}.

For a bounded number of auxiliary wires there are finitely many choices. Their marginal images on $D$ contain the circle and at most finitely many mixed points, since only finitely many additions occur up to any given level. This excludes density for that bound. Proposition~\ref{pr:compact} gives uniform convergence at each fixed triple.

\section{The exact discontinuity at a fixed source}
Let $\Psi_m=\psi^{\otimes m}$ with $\psi$ given in \eqref{eq:matrix8}. Its retained marginal is $r=o^{\otimes m}$. We prove the jump even under a restriction on the direction of perturbation. For $0<\delta<1$ define
\[
 A_{\Psi_m}(\delta)=
 \sup\{c(\Psi_m,\phi):\ \phi\in P_{D^m C},\
 \phi_{D^m}=(1-\delta)r+\delta\tau,\
 \tau\in\relint\Omega_m,\ \tau\ne r\},
\]
where the supremum includes all $C$. Such marginals have distance at most $\delta$ from $r$.

\begin{lemma}[A correlated record]\label{le:record}
For every $m\ge1$ and $0<\delta<1$,
$A_{\Psi_m}(\delta)\ge1-2^{-m}$. In Model~I one can fix $C=D^{3m}$.
\end{lemma}
\begin{proof}
Write $X=D^m$ and let $Y$ be a second copy. For a sign string $i$ of length $m$ let $x_i$ be the corresponding product of the two horizontal endpoints $(1,\pm1,0)$. Let $g_i$ denote the event that the horizontal readout gives $i$. Then $g_i(x_j)$ is the Kronecker delta. The state
\[
 \Gamma=2^{-m}\sum_i x_i\otimes x_i
\]
has both marginals $r$ and passes the equality test $E=\sum_i g_i\otimes g_i$ with certainty. By \eqref{eq:hidden8}, for any channel $T:D^m\to YF$ the substate conditional on $i$ at the output is $2^{-m}T(\psi_2^{\otimes m})$. Hence
\begin{equation}\label{eq:independent}
 (E\otimes u_F)((\id_X\otimes T)\Psi_m)
 =2^{-m}\sum_i(g_i\otimes u_F)T(\psi_2^{\otimes m})=2^{-m}.
\end{equation}
This remains true for joint adaptive processing of all auxiliary inputs.

We must approximate $\Gamma$ by marginals of pure states while avoiding exact equality on $X$. Fix $\varepsilon>0$. The relative open set in $\Omega_{2m}$ defined by
\[
 D_{XY}(\xi,\Gamma)<\varepsilon,\qquad
 \xi_X\in (1-\delta)r+\delta(\relint\Omega_m\setminus\{r\})
\]
is nonempty. Indeed, choose an internal $w\ne r$ and take
$\xi=(1-\lambda)\Gamma+\lambda w\otimes r$ with $0<\lambda<\min\{\delta,\varepsilon\}$. The required $\tau$ is $(1-\lambda/\delta)r+(\lambda/\delta)w$. Density on $XY$ gives a pure $\phi$ on $XYF$ whose $XY$ marginal belongs to the open set. Model~I allows $F=D^{2m}$. Its acceptance exceeds $1-\varepsilon$. Comparing with \eqref{eq:independent} and taking $\varepsilon\downarrow0$ proves the claim with $C=YF$.
\end{proof}

\begin{lemma}[An upper bound for every target]\label{le:upper}
For every normalized $\phi$ on $D^m C$, the replacement channel producing $\phi_C$ gives an output $z=r\otimes\phi_C$ with $D_{D^mC}(z,\phi)\le1-2^{-m}$.
\end{lemma}
\begin{proof}
We show that every physical binary outcome $f$ satisfies
\begin{equation}\label{eq:weak}
 f(z)\ge2^{-m}f(\phi).
\end{equation}
Use \eqref{eq:testcone} with $C=D^k$. It suffices by nonnegative linearity to check a generator $g\otimes a$, with $g$ a product of $m$ basic outcomes and $a$ a product of $k$ such outcomes. Set $y=(\id_{D^m}\otimes a)\phi$. The single-port rule gives $y\in C_m$ and $u^{\otimes m}(y)=a(\phi_C)$. The product outcome $g$ is part of a complete product test, so $0\le g(y)\le u^{\otimes m}(y)$. In particular this applies when $y=0$. Since $g(r)\ge2^{-m}$,
\[
 (g\otimes a)(z)=g(r)a(\phi_C)
 \ge 2^{-m}u^{\otimes m}(y)\ge 2^{-m}(g\otimes a)(\phi).
\]
This proves \eqref{eq:weak} for all physical events, including limits of adaptive tests. As a check, the difference of the two sides for a generator splits into the nonnegative terms
\[
 [g(r)-2^{-m}]\,u^{\otimes m}(y)
 +2^{-m}(u^{\otimes m}-g)(y).
\]
Thus $f(\phi)-f(z)\le(1-2^{-m})f(\phi)\le1-2^{-m}$. Applying the bound to the complement gives the opposite inequality.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{th:main}]
The construction and Lemma~\ref{lem:route8} give the structural claims and the value at zero. For $t>0$ choose $0<\delta<\min\{1,t\}$. Lemmas~\ref{le:record} and~\ref{le:upper} give
\[
 1-2^{-m}\le A_{\Psi_m}(\delta)\le J_{\Psi_m}(t)\le1-2^{-m}.
\]
The same lower and upper estimates apply with the prescribed target size in Model~I. Finally $\lim_{t\downarrow0}m_{D^m}(t)\ge1-2^{-m}$ at each $m$. Taking the supremum over $m$ proves $e_{\rm near}=1$.
\end{proof}

\section{Scope of the counterexamples}\label{sec:scope}
\begin{center}
\small
\begin{tabular}{@{}p{.48\linewidth}p{.21\linewidth}p{.22\linewidth}@{}}
\toprule
Property & Model I & Model II\\
\midrule
Density on each $X$ with auxiliary $X$ & Yes & No in general\\
Compact pure sets on all powers & No & Yes\\
Comparison stable at every fixed triple & No & Yes\\
Comparison exact at equal marginals & Yes & Yes\\
Worst error at $\Psi_m$ for any $t>0$ & $1-2^{-m}$ & $1-2^{-m}$\\
\bottomrule
\end{tabular}
\end{center}
\paragraph{What fails at the limit.}
The test in \eqref{eq:independent} also shows directly that the mixed extension $\Gamma$ of $r$ cannot be obtained from $\Psi_m$ by any auxiliary channel. Indeed, if a pure $\Theta_{XYF}$ had $\Theta_{XY}=\Gamma$, then $\Theta_X=r$. Comparing $\Psi_m$ to $\Theta$ and discarding $F$ would produce $\Gamma$, contradicting \eqref{eq:independent}. Thus the missing purification is that of a specified state on the \emph{composite} $XY$, although $r$ itself has the explicit purification $\Psi_m$. Equivalently, \eqref{eq:hidden8} rules out steering the uniform ensemble of horizontal strings from this source. For any auxiliary event of positive probability the conditional horizontal readout is still uniform, whereas a specified endpoint string gives a deterministic readout. In Model~I a convergent subsequence of the approximants to $\Gamma$ at the fixed target size must have a mixed limit, since a pure limit would purify $\Gamma$. In Model~II, Proposition~\ref{pr:compact} forces the target auxiliary size to tend to infinity along any sequence at this source with marginal discrepancy tending to zero and error bounded away from zero. Taking the supremum over sizes before taking the limit changes the answer. In a full matrix theory the supremum in \eqref{eq:distance} equals trace distance by the positive spectral projector. Here the tests are restricted and the distance is defined entirely by their probabilities.

\paragraph{Comparison with the full matrix problem.}
With all quantum channels and effects available, $c(\psi,\phi)$ is exactly the directed cost $L_1(\psi_X,\phi_X)$ in \cite{li2}. Its sharp bound gives $m_X(t)\le(t+\sqrt{4t-3t^2})/2$ for $0\le t\le1$, uniformly over the two auxiliaries. Our jump concerns this same unit-weight task evaluated with the preparations, channels and tests of the two models. Neither a weighted optimization nor a claim about the fidelity metric is needed for \eqref{eq:jump}.

\paragraph{Why the examples require restricted effects.}
Already for $q_0=(0,1)$ the functional $h_{q_0}/2$ and its complement take values in $[0,1]$ on the disk. If this outcome were physical, its twofold product on $\psi$ would have probability $-1/192$. Under the Euclidean self-duality of the disk cone $L_3$, this witnesses
\[
 \psi\notin L_3\otimes_{\max} L_3
 = (L_3^\vee\otimes_{\min} L_3^\vee)^\vee .
\]
In fact \eqref{eq:negative8} gives the same obstruction to full product-dual positivity at the arity of every addition. Consequently the inclusion in the maximal tensor cone used in the comparison with \cite{cn} already fails for the two-port construction. Thus even this single enlargement of the elementary tests is impossible with the prescribed states. Likewise, \eqref{eq:weak} is an inequality on physical outcomes only. It makes no assertion that $z-2^{-m}\phi$ lies in the state cone.

\paragraph{Ordinary versus reversible comparison.}
The routing proof identifies every factor touching the retained block. Deleting auxiliary-only factors leaves two extensions related by a permutation of the remaining auxiliary wires. The deleted factors need not be the same. If the deleted products are $\beta$ and $\gamma$ respectively, an auxiliary permutation takes $\psi'\otimes\gamma$ to $\phi'\otimes\beta$ for the original pair $\psi',\phi'$. This does not implement an invertible transformation on the original auxiliary alone.

Indeed the elementary reversible group is trivial in the circuit model. Before the original wire is consumed or returned, all classical choices concern only independent preparations. A channel $D\to D$ is therefore a convex mixture of the identity and finitely many channels that first consume the input by a basic test or discarding and then prepare a state conditional on the outcome. To see this, condition on the classical history immediately before the first consumption of the input. Its probability is independent of the input. For each of the at most two outcomes, the remainder of the chosen circuit has a fixed normalized output after averaging over all subsequent branches. If the input never undergoes a test, it is returned unchanged or discarded. Each consuming channel thus has image in a line segment and cannot be an affine automorphism of the disk. An affine automorphism sends every pure state to an extreme point, so all positive-weight channels in such a mixture would have to agree with it on every pure input. Only the identity is possible. Thus pure-state transitivity, even for the closure of the reversible group, fails already on $D$.

\paragraph{Closing the operational sets.}
Fix the input, output and finite outcome labels. Take the closure of the \emph{tuples} of branch maps in the finite-dimensional topology of linear maps. This preserves their common normalization constraint. For any fixed reference and input, tensor extension and evaluation are continuous, and the output cone is closed. Hence every limiting event remains positive with every reference. This argument fixes an arbitrary reference before passing to the limit and needs no uniform bound on its size.

For a finite controlled circuit of limiting instruments, approximate every node by a sequence of actual instruments with its given labels. Each final event is a finite sum of compositions and tensor products of the node maps. Simultaneous approximation therefore gives convergence of the whole tuple, including coarse-grained outcomes. No division by a success probability enters this argument. In particular \eqref{eq:testcone} still holds by closedness, even if the approximating circuits have unbounded depth. The normalized bases were compact and all their states preparable, so the pure sets are unchanged. Suprema over binary effects and infima over channels in \eqref{eq:distance}--\eqref{eq:error} are unchanged by continuity. Exact routings remain available.

Closing test tuples also cannot restore $\mathsf T$ on the disk. In affine coordinates, channels of linear part of rank at most one form a compact subset of the disk endomorphisms. Indeed the rank bound is closed and the images of an affine basis are bounded. The convex hull of this subset together with the identity is compact in finite dimension and contains every elementary channel of the circuit model. Any automorphism in the hull must coincide with every positive-weight term on all pure inputs by extremality. The rank bound rules out all terms except the identity. This also covers channels that acquire an inverse only after tuple closure.

\paragraph{Conclusion.}
The two constructions separate the compactness of pure preparations from control of the size of a purifying register. Either missing condition can prevent a dense family of purifications from covering the state space, even when pure extensions agree up to exact processing at every coincident marginal. Equation~\eqref{eq:jump} quantifies the resulting lack of stability with the source held fixed.

\paragraph{Funding.}
This work was supported by the National Natural Science Foundation of China (Grant No.~12571003).

\end{document}